\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.04in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype,xcolor}
\definecolor{ink}{HTML}{154F65}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={When only the label matters. Instance-optimal sampling up to constants for one or many draws},
 pdfauthor={Kunal Tyagi}]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{cor}{Corollary}
\newtheorem*{claim}{Claim}
\newcommand{\E}{\mathbb E}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\Bin}{\mathrm{Bin}}
\newcommand{\Pois}{\mathrm{Pois}}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Read}{\mathcal R}
\allowdisplaybreaks[1]
\title{\bfseries When only the label matters\\[8pt]
\large\mdseries Instance-optimal sampling up to constants for one or many draws}
\author{Kunal Tyagi\\[2pt]\small\href{mailto:hello.jay.tyagi@gmail.com}{\texttt{hello.jay.tyagi@gmail.com}}}
\date{30 December 2026}
\begin{document}
\maketitle
\begin{abstract}
How many weights must a sampler read to return independent categorical labels? Each weight lies in a known positive interval. A read reveals its exact value and can serve every draw. We give sampling rules that are instance-optimal up to constant factors. At each input we compare with the cheapest expected read cost of any sampler exact throughout the box, even one designed for that input.

For any number $m$ of draws at unit prices, a Poisson sampler with thinning costs at most 48 times a lower bound built from binomial distances and the diameter of the output laws. In a two-label example, coordinating the reads saves a factor of order $\sqrt m$ over independent programs sharing a cache. For one draw we give a factor below $1.727$ at unit prices and a factor of two at arbitrary positive prices. Even at unit prices every one-draw rule has worst-case factor at least $1.5$.

On two language model heads, a separate policy retaining partial samples beats a lower bound for independent programs by only $0.029\%$ and $1.85\%$ at $4{,}096$ draws per prefix. These comparisons concern distinct reads alone.
\end{abstract}

\section{Exact labels at minimum expected cost}\label{sec:1}
Suppose a sampler knows an interval for each weight and can pay to learn any weight exactly. How close can one sampling rule come, on every input, to the cheapest rule tailored to that input? Both rules must return the right distribution throughout the box. A rule that guesses the input correctly can save reads, but it must also know how to recover when its guess is wrong. We characterize the cost of this advantage and give rules that compete without a guess.

The distinction between independent labels and independent decisions to read is already visible with two labels. Suppose the first weight lies in $[1,1+1/m]$ and the second equals one. For one draw the probability of a read can be as small as $1/(4m+2)$. With $m$ independent one-draw programs sharing only a cache, the chance of paying at least once stays bounded away from zero. Drawing a single count and placing the labels uniformly needs just $\Theta(m^{-1/2})$ expected reads. Section~\ref{sec:6} proves the separation and gives a rule for general intervals.

\paragraph{One oracle, many possible truths.}
Let $J=\{1,\ldots,n\}$ with $n\ge2$. Public bounds define a Cartesian product
\[
 \mathcal W=\prod_{j\in J}[L_j,U_j],\qquad 0<L_j\le U_j<\infty.
\]
At an unknown $w\in\mathcal W$ a query of $j$ reveals $w_j$ at cost $c_j>0$. Cache its answer. The algorithm must terminate almost surely at every $w$ and produce an ordered tuple with law $P_w^{\otimes m}$, where
\[
 W=\sum_j w_j,\qquad p_i=P_w(i)=w_i/W,\qquad m\in\{1,2,\ldots\}.
\]
Every tuple probability matters. The procedure may use any coupling across inputs. It may return labels without querying them. Fixed coordinates can be used freely. With one coordinate the answer is deterministic.

We count only distinct paid reads. Arithmetic, comparisons, exact randomness and local sampling are idealized as free. For a sampler $A$ write $\Read_A$ for its read set. The benchmark is
\[
 \OPT_m(w;c)=\inf_{A\text{ exact throughout }\mathcal W}
       \E_w\!\left[\sum_{j\in\Read_A}c_j\right].
\]
The random tape is independent of the hidden input. A decision can use public data, randomness and earlier answers. The benchmark allows a different program for each $w$. It may hardwire that point as a candidate and compare its coordinates with the answers obtained. It still has to return exactly the right law on every other input. We suppress $c$ at unit prices.

\paragraph{Instance optimality up to a factor.}
For each set of public parameters $(\mathcal W,m,c)$ we seek a single program $A$ such that, simultaneously for all $w\in\mathcal W$,
\[
    \E_w\!\left[\sum_{j\in\Read_A} c_j\right]\le K\,\OPT_m(w;c).
\]
This also requires zero cost wherever the optimum vanishes. We take ratios only at positive optima. The guarantees below allow arbitrary interval widths and any number of labels.

\begin{center}
\begin{tabular}{@{}llll@{}}
\toprule
Draws & Prices & Factor $K$ & Method\\
\midrule
Any $m$ & Unit & $48$ & Counts and thinning (Theorem~\ref{thm:5})\\
One & Unit & $1.726699$ & Two contenders (Theorem~\ref{thm:3})\\
One & Arbitrary & $2$ & Saved marks (Theorem~\ref{thm:4})\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{How to read the results.}
Section~\ref{sec:3} gives an exact linear program for the benchmark. With one draw it has a closed form whenever no label has probability above one half. Sections~\ref{sec:4} and~\ref{sec:5} use constraints from this program to compare search rules with all exact samplers. For repeated draws, Section~\ref{sec:6} gives a simpler estimate of the optimum and a sampler that achieves it up to the stated factor. Section~\ref{sec:7} measures the room for savings on two model heads. In that application, a local approximation gives an interval for each score, and fetching a precise row costs one read. The comparison assumes that repeated draws use one common prefix. A decoder with more information about feasible combinations of scores could face a smaller problem.

\section{Three requirements for an exact sample}\label{sec:2}
Our benchmark requires the joint law of the labels at each input. It leaves free both the choice of which weights to inspect and the coupling between runs at different inputs. Two common additional requirements have different costs.

\paragraph{Returning a payload.} Zhang~\cite[Lemma 1 and Theorem 2]{r1} studies the interval oracle with mandatory acquisition of every returned item. In that model the optimal probability of reading $i$ is
\[
 1-\left(1-\frac{U_i}{S_i+U_i}\right)^m,\qquad S_i=W-w_i .
\]
The proof raises $w_i$ to $U_i$ and charges every output containing $i$ to a read. The probability of the first read of $i$ is invariant under this change. We use the same invariance, but an emitted label here need never have been read. For example, with all intervals $[1,1+\varepsilon]$, propose a uniform label and an independent uniform mark on $[0,1+\varepsilon]$. Accept a mark at most one immediately. Otherwise read the proposed weight and accept if the mark is at most that weight, restarting on failure. Each trial has probability $\varepsilon/(1+\varepsilon)$ of requesting a weight and at least $1/(1+\varepsilon)$ of accepting. Summing over trials gives at most $\varepsilon$ expected reads for one label. Mandatory acquisition costs at least one read. Zhang explicitly distinguishes the index-only case in Section~7 and uses exponential arrival bounds and a Poisson pilot for other questions.

\paragraph{Reproducing specified noise.}
One may instead require the exact winner of a given collection of independent exponential clocks. This fixes the output on each realization of those clocks, almost surely at every input. Section~\ref{sec:3.1} gives an example in which the cost rises from $2/3$ to $14/15$. The one-draw algorithms here do certify race winners. Their cost bounds compare them with all samplers that return the required law, including those free to change the coupling.

\paragraph{Common mass and search.}
Sampling the part common to many laws is classical~\cite{r2}. Song and Shah~\cite{r3} study common mass and fixed races under interval uncertainty for nucleus sampling. Perturbation search~\cite{r4,r5} and shared exponential clocks~\cite{r6} provide other couplings. Bampis et al.~\cite{r14} discuss pairs that witness unresolved minima. The randomized $1+1/\sqrt2$ guarantee of Mei{\ss}ner~\cite[Theorem 1.27]{r20} for nonuniform costs on matroid bases also applies to verifying a realized minimum at rank one. Our comparison needs lower bounds that remain valid when the only constraint is the output law. We use standard squeeze rejection~\cite{r7}, Poisson sampling~\cite{r8} and coupling arguments.

\paragraph{Scope of the comparison.} Remote sampling~\cite{r9} refines precision under a communication budget. Exact vocabulary screening and dense sampling~\cite{r10,r11,r12} have different memory or computation costs. Mausberg~\cite[Theorem B.2]{r23} certifies the winner for a fixed noise field. The indexed abstract for the far-memory decoder~\cite{r12} specifies fixed-counter Gumbel decisions. The public record for PhotoFinish~\cite{r24} describes adaptive precision under fixed Gumbel perturbations and reports a competitive comparison in a two-level access model. To compare competitive factors directly one would have to check whether the comparator must preserve the same perturbations. Our denominator allows any coupling and any exact output program. For PhotoFinish and the far-memory submission~\cite{r12} only indexed abstracts and review records were accessible. We cannot rule out further overlap. Our claims concern the stated oracle, with no general priority claim about exact decoding.

\section{The exact benchmark at an input}\label{sec:3}
Fix $w$, called the anchor. The probability of returning an outcome without reading any coordinate of $B$ stays the same at every input agreeing with $w$ outside $B$. The resulting constraints on the \emph{joint} distribution of the answer and the read set suffice to attain the optimum.

For now let $\mathcal Y$ be any finite set of possible outputs, with target probabilities $Q_v(y)$ evaluable after reading all of $v$. Write
\[
 \rho_y(B)=\inf_{\substack{v\in\mathcal W\\v_{J\setminus B}=w_{J\setminus B}}}Q_v(y),
 \qquad c(S)=\sum_{j\in S}c_j .
\]
We call $\rho_y(B)$ the capacity for returning $y$ while avoiding $B$.

\begin{thm}[Pointwise optimum]\label{thm:1}
The minimum expected cost at $w$ over samplers exact for all $v\in\mathcal W$ equals the minimum of
\[
       \sum_{y\in\mathcal Y}\sum_{S\subseteq J} c(S) f_y(S)
\]
over nonnegative masses subject to
\[
 \sum_S f_y(S)=Q_w(y),\qquad
 \sum_{S:S\cap B=\varnothing} f_y(S)\le \rho_y(B)
 \quad(y\in\mathcal Y,\ B\subseteq J).
 \tag{1}\label{eq:1}
\]
\end{thm}
\begin{proof}
Let $f_y(S)$ be the probability of returning $y$ and reading exactly $S$ at the anchor. Couple a run at $w$ and a run at a fixed alternative $v$ with the same random tape. If the two inputs agree outside $B$, the runs coincide up to the first read of $B$, including their outputs if no such read occurs. This bounds the avoidance mass by $Q_v(y)$ separately for every $v$. Taking the infimum proves necessity.

Conversely draw $(y,S)$ from a feasible solution. Inspect $S$ and return $y$ if every answer matches the anchor. Otherwise inspect everything. At the actual input $v$ this reveals $B=\{j:v_j\ne w_j\}$. Write $g_y(B)$ for the left side of the inequality in \eqref{eq:1}. This is the unconditional mass already returned as $y$, since the shortcut succeeds exactly when $S$ avoids $B$. On the remaining branch draw an outcome with masses proportional to
\[
                         Q_v(y)-g_y(B).
\]
These masses are nonnegative and sum to the mismatch probability. A zero total is a null branch. Thus the program is exact on every input and pays at most the objective at $w$. Fixed coordinates may be removed from every $S$, since removing them from a change set leaves the capacity unchanged. The feasible set is compact and reading everything is feasible.
\end{proof}

\paragraph{Independent labels.}
For $m$ draws use the count vector $k$ as the outcome. From an exact tuple one obtains the counts for free. Conversely, given counts, a uniform permutation of the corresponding multiset recovers the ordered product law. Up to an additive constant the log mass at log weights $x_j=\log v_j$ is
\[
                  \sum_j k_j x_j-m\log\sum_j e^{x_j}.
\]
It is concave, so on each allowed log-weight box a vertex attains the minimum. This gives a finite linear program for $\OPT_m(w;c)$. The program can be very large, and its solution assumes a chosen anchor. Section~\ref{sec:6} gives a single rule for all inputs at unit prices.

\paragraph{One label.}
Write $u_j=U_j-w_j$ and $S_i=W-w_i$. To minimize the probability of $i$, move its own weight down and its rivals up whenever allowed. This gives
\[
 \rho_i(B)=\frac{\ell}{\ell+S_i+\sum_{j\in B\setminus\{i\}}u_j},
 \qquad \ell=\begin{cases}L_i&i\in B,\\w_i&i\notin B.\end{cases}
\]
Write $d_i(B)=p_i-\rho_i(B)$. The linear program separates by output, so we can bound the expected cost contributed by each label individually.

\subsection{When the individual charges suffice}\label{sec:3.1}
For each output $i$ the singleton inequalities in \eqref{eq:1} force a cost of at least $\sum_j c_j d_i(\{j\})$. They are simultaneously attainable over all coordinates for every output except possibly one.

\begin{thm}[No majority]\label{thm:2}
If $p_i\le1/2$, the optimum contribution of $i$ equals its singleton lower bound. In particular, if $\max_i p_i\le1/2$,
\[
             \OPT_1(w;c)=\sum_j c_j
    \left(\frac{U_j}{S_j+U_j}-\frac{L_j}{S_j+L_j}\right).
\]
\end{thm}
\begin{proof}
Abbreviate $p=p_i$, $T=L_i+S_i$, $b=L_i/T\le p$. Conditional on proposing $i$ at the anchor, draw independent clocks with the indicated rates,
\[
 X\sim\mathrm{Exp}(W),\quad X_j\sim\mathrm{Exp}(u_j)\ (j\ne i),\quad
 Y\sim\mathrm{Exp}(\gamma),\qquad \gamma=Wb/(p-b).
\]
Zero rates give infinite times and $Y=0$ if $b=p$, interpreting the formulas below by the infinite-rate limit. Include $j\ne i$ in the probe set when $X_j<X$ and include $i$ when $Y>X$.

For a rival set of total increment $u$, the unconditional mass avoiding it while proposing $i$ is $pW/(W+u)$, exactly its capacity. If the avoided set also includes $i$, integrating over $X$ gives mass
\[
 p\left(\frac W{W+u}-\frac W{W+u+\gamma}\right)
  =\frac b{(1+z)(1+ez)},\qquad z=u/W,\quad e=(p-b)/p .
\]
This equals $b$ at $u=0$. For all $u$ it is at most $b/(1+u/T)$, the required capacity, since $W/T=(1-b)/(1-p)$ gives
\[
 (1+z)(1+ez)-(1+u/T)=ez\left(\frac{1-2p}{1-p}+z\right)\ge0 .
\]
Thus every singleton constraint is tight. Summing over $i$ for a given $j$ telescopes the opposing changes of probability into the displayed endpoint gap.
\end{proof}
The construction is tailored to the anchor. It identifies a target against which a rule without such knowledge can be tested.

\paragraph{The cost of three output requirements.}
Take unit prices, the box $[1,4]^2$ and the anchor $(2,2)$. Theorem~\ref{thm:2} gives $2/3$ expected reads for the label alone. For each label $i$, assign mass $1/6$ to each of $\varnothing,\{1\},\{2\}$ in \eqref{eq:1}. These masses fit because the singleton capacities are $1/3$ and the full-set capacity is $1/5$.

For a specified race let $E_1,E_2$ be independent unit exponentials. Its winner minimizes $E_i/w_i$. The ratio $E_1/E_2$ has distribution function $x/(1+x)$. If the ratio lies in $(1/4,4)$, the two extreme orders of the weights give different winners, so certification requires a read. On $(1/2,2)$ either single inspection at the anchor still permits both orders. These tests use only finitely many alternative inputs. Reading the first weight whenever needed and the second only when the order remains unresolved attains this lower bound. The expected cost is $3/5+1/3=14/15$.

With mandatory acquisition, each weight has optimal read probability $2/3$ by Section~\ref{sec:2}. Cached rejection attains both probabilities and always makes at least one read. Figure~\ref{fig:contracts} shows how the full cost distributions differ.

\begin{figure}[htbp]
\centering
\begingroup\small
\setlength{\fboxsep}{0pt}
\newcommand{\segment}[3]{\colorbox{#1}{\makebox[#2]{\rule[-2.4pt]{0pt}{13pt}#3}}}
\newcommand{\zero}[2]{\segment{ink!10}{#1}{#2}}
\newcommand{\one}[2]{\segment{ink!35}{#1}{#2}}
\newcommand{\two}[2]{\segment{ink}{#1}{\color{white}#2}}
\begin{tabular}{@{}lcr@{}}
\toprule
Requirement & \zero{9pt}{} No read\quad \one{9pt}{} One read\quad \two{9pt}{} Two reads & Mean\\
\midrule
Label alone    & \zero{75pt}{$1/3$}\one{150pt}{$2/3$} & $2/3$\\[1pt]
Specified race & \zero{90pt}{$2/5$}\one{60pt}{$4/15$}\two{75pt}{$1/3$} & $14/15$\\[1pt]
Payload        & \one{150pt}{$2/3$}\two{75pt}{$1/3$} & $4/3$\\
\bottomrule
\end{tabular}
\endgroup
\caption{Read counts on $[1,4]^2$ at $(2,2)$ for the three optimal constructions above. Segment widths give probabilities. Specifying the noise can raise the mean cost even though the probability of paying nothing increases.}
\label{fig:contracts}
\end{figure}

\subsection{Three labels and a strict gap}\label{sec:3.2}
One might charge all changed sets while recording only marginal reads. For each output write $x_j=\sum_{S\ni j} f_i(S)$. A union bound gives the fractional relaxation
\[
 x_j\ge0,\qquad \sum_{j\in B}x_j\ge d_i(B)\quad(B\subseteq J).
\]
At unit prices minimize $\sum_j x_j$. With two coordinates it suffices to place the two read events at opposite ends of an interval of length $p_i$, capping each size at $p_i$. This maximizes their union and meets every constraint. Here is a failure with three coordinates.

\paragraph{Exact witness.} Index from zero. Let
\[
 L=(1/2,1/2,1/2),\qquad w=(8,1/2,1/2),\qquad U=(8,3,17/2).
\]
For output zero, $p=8/9$. In the order $0,1,2,01,02,12,012$ the capacities are
\[
 \rho=(1/3,\ 16/23,\ 8/17,\ 1/8,\ 1/19,\ 16/39,\ 1/24).
\]
The relaxation admits $(5/9,5/24,64/153)$, attaining the lower bound $d_0(01)+d_0(2)=1447/1224$. But summing all three pair avoidance constraints gives $3 f_0(\varnothing)+\sum_j f_0(\{j\})\le\sum_{|B|=2}\rho_0(B)$. Charging at least two for each larger set forces cost at least
\[
                2p-\rho_0(01)-\rho_0(02)-\rho_0(12)=21161/17784.
\]
The following feasible masses attain this and the other two outputs' full-set bounds. Each column is a queried set. A dash denotes zero.
\begin{center}
\begin{tabular}{crrrrrr}\toprule
Output & $\varnothing$ & $0$ & $1$ & $2$ & $02$ & $12$\\ \midrule
0 & -- & $16/39$ & $1/19$ & $1/8$ & $3/20$ & $13427/88920$\\
1 & $1/34$ & -- & -- & $4/153$ & -- & --\\
2 & $1/23$ & -- & $5/414$ & -- & -- & --\\ \bottomrule
\end{tabular}
\end{center}
The optimum is $8539723/6953544$, exceeding the relaxed value $2021/1656$ by $97/12597$. The accompanying program \texttt{anchor.py} checks all inequalities with rational arithmetic. Thus a fractional covering argument alone can lose information even for one draw.

\section{Two live contenders}\label{sec:4}
A race interval can leave the winner uncertain even when only one additional inspection is needed. With exactly two live contenders, either inspection could settle the race. Randomizing the first choice limits the penalty for starting with the wrong one. With more contenders we can afford a simpler search because multiple unresolved rivals strengthen the lower bound.
\begin{thm}[Unit prices]\label{thm:3}
Let $r\in(1/4,1/3)$ solve $4r^3-6r^2+5r-1=0$. There is a single exact rule of expected cost at most $(2-r)\OPT_1(w)$ at every input, where $2-r=1.7266988\ldots$.
\end{thm}
\paragraph{Rule.} Draw independent unit exponentials $E_j$. Write
\[
       a_j=E_j/U_j,\qquad t_j=E_j/w_j,\qquad b_j=E_j/L_j .
\]
Only the earliest and latest times $a_j,b_j$ are public. Since $t_j$ have independent exponential laws of rates $w_j$, the minimizer has the required distribution. Delete indices with $a_j>\min_k b_k$. Let $K$ be the number still live.
\begin{itemize}\setlength{\itemsep}{1pt}
\item If $K=1$, return the sole contender for free.
\item If $K=2$, read a uniform one of the pair. If its time is below the other's earliest time or above the other's latest time, the order is settled. Otherwise read the second.
\item If $K\ge3$, read in ascending $a_j$ until the best true time seen beats every remaining earliest time.
\end{itemize}
These tests always identify the minimum. Cross-index ties have probability zero at each input and may be settled by reading everything. Count even scheduled inspections of publicly fixed weights for upper bounds.

\paragraph{What any competitor must pay.}
Fix output $i$. Scale all rates by $1/W$ for analysis so that $W=1$. Write $p=w_i$, $T=1-p+L_i$, $b=L_i/T$, $h=p-b$ and $v_j=U_j-w_j$ for rivals $j\ne i$. With $v_B=\sum_{j\in B}v_j$ and $z$ the total rival increment define
\[
 A_j=\frac{p v_j}{1+v_j},\quad A=\sum_{j\ne i} A_j,\quad
 H(B)=\frac{b v_B}{T+v_B},\quad e=\frac{b z}{T+z},\quad a=\frac{p z}{1+z}.
\]
Use unconditional costs on tapes returning $i$. If the competitor contributes $M$, put $D=M-h$. Applying \eqref{eq:1} to $\{i\}\cup B$ and separately charging every rival outside $B$ gives
\[
           D\ge H(B)+\sum_{j\ne i,\,j\notin B} A_j,\qquad D\ge\max(A,e).
 \tag{2}\label{eq:2}
\]

\subsection{Why the improvement is uniform}\label{sec:4.1}
On a win of $i$, call it pivotal if some rival's true time beats $b_i$. Pivotal wins have mass $h$ because wins that survive lowering $i$ to $L_i$ have mass $b$. Let $P$ count rivals with $a_j<t_i$. Raising the rivals in $B$ to their upper bounds leaves win mass $p/(1+v_B)$. Thus the integral of $P$ over wins is $A$, and the mass with $P\ge1$ is $a$.

On nonpivotal wins $b_i$ is the minimum latest time. The mass of such wins with a live rival from $B$ is $H(B)$, by additionally raising those rivals. Write $R_2$ for nonpivotal wins with two or more live rivals. Including each rival in $B$ independently with probability $1/2$ hits one with probability at least $1/2$, or at least $3/4$ when two are live. Averaging \eqref{eq:2} yields
\[
 D\ge A/2+e/2+R_2/4,\qquad R_2\le 2(2D-A-e).
\]
Visiting the live indices in increasing order of $a_j$ after the free singleton exit costs $A+h+e$ on this output. It pays for the $P$ earlier starters and, on every contested win, the winner. With two contenders the winner alone certifies the answer exactly when $P=0$. The loser alone does so exactly on nonpivotal wins.
\begin{center}
\begin{tabular}{ccrrl}\toprule
Pivotal & $P$ & Ascending & Uniform first & Mass used below\\ \midrule
No & 0 & 1 & 1 & \\
No & 1 & 2 & $3/2$ & $u$\\
Yes & 0 & 1 & $3/2$ & $v$\\
Yes & 1 & 2 & 2 & \\ \bottomrule
\end{tabular}
\end{center}
A deleted rival cannot change the order of the live pair. If $i$ has the larger latest time, its live opponent already makes it pivotal. Counting wins with $P\ge1$ gives $a\le h-v+R_2+u$ and clearly $v\le h$. The proposed cost $C$ satisfies both
\[
 \begin{aligned}
 C&=A+h+e+(v-u)/2\le A+e+3h/2,\\
 C&\le A+e+3h/2-a/2+R_2/2\le 2D+3h/2-a/2 .
 \end{aligned}\tag{3}\label{eq:3}
\]
The first inequality is useful when $A$ or $e$ is small. The second rewards the overlap created by the random first read.

\subsection{The limits of query order}\label{sec:4.2}
Suppose $D>0$. Set $x=1-A/D$ and $y=1-e/D$. If $e>0$ and $q=a/e<1$ we claim
\[
 x\ge f(q)=\frac{(1-q)^2}{1-q+q^2}.
\]
Include each rival in $B$ independently with probability $t=1-(T+z)/(1+z)\ge1-q$, using $q=(p/b)(T+z)/(1+z)$. Conditioning on inclusion of each summand and applying Jensen to the reciprocal gives
\[
 \E H(B)\ge tb\sum_j\frac{v_j}{T+v_j+t(z-v_j)}=\frac{t A}{q},
\]
since each denominator equals $(1-t)(1+v_j)$. By \eqref{eq:2}, $D\ge(1-t)A+tA/q\ge A[1+(1-q)^2/q]$, as claimed.

Now $\max\{x+y,a/(2D)\}\ge r$. Otherwise $y<r$, $e>0$, and $q<2r/(1-y)<1$. Since $f$ decreases on $[0,1]$,
\[
 x+y\ge y+f(2r/(1-y))\ge f(2r)=r.
\]
Indeed at $s=2r/(1-y)$ the derivative of the middle expression in $y$ is $1-s^2(1-s^2)/[2r(1-s+s^2)^2]\ge1-2/(9r)>0$. The cubic defining $r$ is increasing and equivalent to $f(2r)=r$. Thus \eqref{eq:3} gives $C\le(2-r)D+3h/2\le(2-r)M$. If $D=0$, use the first bound in \eqref{eq:3}. Sum over outcomes and take the infimum to prove Theorem~\ref{thm:3}. \hfill$\square$

\paragraph{A binary obstruction for every universal rule.}
Let $t>1$, $L=(1/t,1)$ and $U=(t,t^2)$. At both $L$ and $U$, output 2 has probability $t/(t+1)$. At $(t,1)$ this falls to $1/(t+1)$. Hence the rule must read coordinate 1 at $L$, and coordinate 2 at $U$, each with probability at least $d=(t-1)/(t+1)$. The identity of the first read is independent of the input. Its two probabilities sum to at least $d$. If the first read is 1 with probability at least $d/2$, use $U$. Otherwise use $L$. At $U$ the required probability of reading 2 is at least $d$, and a first read of 1 adds its own cost. The roles reverse at $L$. Thus the chosen input costs at least $3d/2$. The optimum at each is at most $1+1/(t+1)$ by \eqref{eq:1}. On output 2 probe only the decisive coordinate. On output 1 probe both. The former is feasible because changing the other coordinate cannot lower the probability of 2. Letting $t$ grow gives the lower bound $3/2$.

\section{Unequal prices}\label{sec:5}
\begin{thm}[Weighted guarantee]\label{thm:4}
For one draw and arbitrary positive prices there is a rule with expected cost at most $2\OPT_1(w;c)$ simultaneously at every input. The worst-case ratio of this particular rule is exactly two.
\end{thm}
Use the clocks of Section~\ref{sec:4}. The label $k$ of smallest $b_k$ is the only possible winner whose \emph{latest} arrival might already beat every rival's true time. A high price for finding $t_k$ makes it attractive to test cheap rivals first. The difficulty is deciding how long to keep doing so.

\paragraph{Rule with saved marks.}
Independently mark each rival $j\ne k$ with probability $c_j/(c_k+c_j)$, conditional on $k$. No mark depends otherwise on the clocks.
\begin{enumerate}\setlength{\itemsep}{4pt}
\item Inspect rivals with $a_j<a_k$ in increasing $a_j$. Before each inspection and at exhaustion, stop if the best known time beats all unread earliest times, including $a_k$. Save the marks of inspected rivals.
\item If the preceding phase did not stop, buy $k$ immediately if there is a saved positive mark or a checked time below $b_k$.
\item Otherwise continue through the remaining rivals with $a_j<b_k$ in increasing $a_j$. Buy $k$ \emph{before} a marked rival. Read an unmarked rival and buy $k$ if its time beats $b_k$. If this list ends without a purchase of $k$, return $k$ unread.
\item Upon buying $k$ in either step, switch immediately to ordinary increasing-$a_j$ search. Retain all checked times, including $t_k$. A marked rival bypassed for $k$ remains eligible. Stop as soon as the best known time beats every unread earliest time.
\end{enumerate}
Every stop certifies the actual race winner. In particular when $k$ is returned unread all checked rivals lose to its latest time and every remaining rival starts later still.

\paragraph{Why remember marks?} A positive mark in the first phase does not interrupt the search for an already certified winner. It prevents the algorithm from spending more on uncertain rivals later. The saved information is needed to subtract a term in the cost comparison.

The mark probability itself is the inverse-price coin of Pitt's weighted vertex-cover algorithm \cite[Section 5.1]{r13}. Here the mark of a rival already inspected can still cause a purchase. The comparison with the distributional benchmark requires the overlap argument below.

\subsection{Paying for speculative reads}\label{sec:5.1}
Work conditional on output $i$ and in units of $c_i$. Each exact procedure has the same probability $p_i$ of this output. For rivals put
\[
 r_j=c_j/c_i,\quad \theta_j=r_j/(1+r_j),\quad
 d_j=(U_j-w_j)/W,\quad T=(W-w_i+L_i)/W.
\]
Write $d(B)=\sum_{j\in B}d_j$ and
\[
 R(B)=\frac{d(B)}{1+d(B)},\qquad
 S(B)=1-\frac{L_i/w_i}{T+d(B)}.
\]
Call rivals with $a_j<t_i$ mandatory for the race. By the same surviving-win calculation as in Section~\ref{sec:4}, $R(B)$ is the chance at least one is in $B$. The event for $S(B)$ is pivotality of $i$ or some $j\in B$ having $a_j<b_i$. Generate independent mark sets for each potential $i$ and only use the one for $k$. For the set $B$ marked for $i$ define
\[
 R=\E_B R(B),\qquad S=\E_B S(B),\qquad
 M_0=\sum_{j\ne i} r_j R(\{j\}),\qquad \mu=\sum_{j\ne i}\theta_j R(\{j\}).
\]

\paragraph{Cost of the rule.} Its expected normalized cost $A$ obeys
\[
                       A\le M_0+2S-R. \tag{4}\label{eq:4}
\]
Mandatory losses cost at most $M_0$. The winner costs at most $S$ since a nonpivotal win implies $k=i$ and then buying $i$ requires a mark before $b_i$. When $k\ne i$ we have $t_i<t_k\le b_k<b_i$. If $t_i<a_k$ the first phase certifies $i$ without buying $k$. Otherwise $a_k<t_i$ and all first-phase rivals start before $t_i$. If $i$ is checked there, $t_i<b_k$ triggers purchase of $k$ at phase end. If it is still unread, the next search buys $k$ no later than processing $i$. Thus before this purchase all losing reads are mandatory. After it, ascending order still inspects only mandatory losers.

The remaining reads can only occur when $k=i$, before buying $i$, with $t_i<a_j<b_i$. No mandatory rival can have been marked if such a candidate is reached. Conditional on the clocks and reaching it, its mark is still fresh. Its expected cost $r_j(1-\theta_j)=\theta_j$ equals the probability of marking it. These first-mark events are disjoint and lie in the event for $S$ outside that for $R$. Thus these speculative reads cost at most $S-R$, proving \eqref{eq:4}.

\subsection{The comparator saving}\label{sec:5.2}
\paragraph{Overlap in the race.} Put $f(x)=x/(1+x)$. We first show $R\ge f(\mu)$. On a win, $Wt_i$ is unit exponential and the other arrivals have independent exponential residuals given $t_i$. A rival is mandatory if its residual is below $(U_j/w_j-1)t_i$. Thus the number $N$ of marked mandatory rivals has the law of the number of arrivals before a unit-rate stop, using one independent clock of rate $d_j$ per rival, enabled with probability $\theta_j$. A zero or disabled rate never arrives. Then $\E N=\mu$ and $\Prob(N\ge1)=R$.

For each $j$ condition on the first enabled arrival among \emph{other} rivals at time $s$ and on the stop exceeding $s$. The probability that $j$ arrives after $s$ but before the stop is $\theta_j e^{-d_js}d_j/(1+d_j)\le\theta_j R(\{j\})$. The conditioning event of some other arrival before the stop has probability at most $R$. Summing counts every arrival except the first, giving $\mu-R\le R\mu$.

\paragraph{Overlap in an arbitrary program.} Conditional on output $i$, let $I$ indicate its read, $F$ be the set of read rivals, and put
\[
 Q=\sum_{j\in F}r_j,\quad V=\sum_{j\in F}\theta_j,\quad
 \Pi=\prod_{j\in F}(1+r_j)^{-1},\quad C=\E Q,\quad M=\E I+C .
\]
By \eqref{eq:1}, $\Prob(j\in F)\ge R(\{j\})$. Thus $C-M_0\ge\E V-\mu\ge0$. For fixed $B$ the probability of $I=0,F\cap B=\varnothing$ is at most $1-S(B)$. Average over the independent marks. This gives $1-S\ge\E[(1-I)\Pi]$, hence
\[
             M-S\ge\E[Q-1+\Pi],\qquad 2(Q-1+\Pi)\ge Q-f(V).
\]
For the second inequality, $2\log(1+r)\le r+r/(1+r)$ by differentiation. Thus $\Pi\ge e^{-(Q+V)/2}$. The function $Q-2+2e^{-(Q+V)/2}+f(V)$ increases with $Q\ge V$. Along $Q=V$ it starts at zero and has derivative $1-2e^{-V}+(1+V)^{-2}\ge0$, since $e^{-V}\le(1+V)^{-1}$.

By concavity and the unit Lipschitz bound of $f$,
\[
 2(M-S)\ge C-f(\E V)\ge M_0-f(\mu)\ge M_0-R.
\]
Combine with \eqref{eq:4}, multiply by $p_i c_i$ and sum. This proves the factor two.

\subsection{Sharpness of the weighted rule}\label{sec:5.3}
Take an integer $t>1$. Give item 0 price one, interval $[1,t^4]$ and weight $t^3$. Give each of $t^2$ rivals price $1/t$, interval $[t^{-5},1]$ and its lower weight.

\paragraph{A cheap strategy at this input.} Read item 0 immediately, then use rejection with upper weights $(w_0,1,\ldots,1)$. This is exact throughout the box. The expected number of rival proposals at the specified input is $t^2/(t^3+t^{-3})$, by dividing the per-step rival probability by the acceptance probability. Even charging repeated rival proposals, the total expected cost is at most $1+t^{-2}$.

\paragraph{The price of deferring the large item.} Consider the clock event
\[
       G=\{b_0<\min_{j\ne0}t_j,\qquad t_0<\min_{j\ne0}a_j\}.
\]
By two exponential races,
\[
              \Prob(G^c)\le\frac{t^{-3}}{1+t^{-3}}+\frac1{1+t}.
\]
On $G$ the first phase is empty, $k=0$, there are no mandatory losers and no deterministic trigger. Let $K$ count the rivals whose earliest times precede $b_0$. Each has mark probability $\theta=1/(t+1)$. Conditional on these clocks the expected cost is
\[
                       2[1-(1-\theta)^K].
\]
Indeed, at each reached candidate the expected cost of an unmarked read equals that of a mark. The first mark buys 0 and immediately certifies victory.

Generate the marks for item 0 even off $G$. Unconditionally the probability of no mark before $b_0$ is $\E[1/(1+J')]$ for $J'\sim\Bin(t^2,\theta)$, by racing enabled unit clocks against the rate-one latest time. Integration of the generating function gives
\[
       \E[1/(1+J')]=\frac{1-(1-\theta)^{t^2+1}}{(t^2+1)\theta}\longrightarrow0 .
\]
The rule pays at least $2(1-\Prob(G^c)-\E[1/(1+J')])$ in expectation. Its ratio approaches two, finishing Theorem~\ref{thm:4}. Whether another rule for arbitrary prices can improve the guarantee remains open. \hfill$\square$

\section{A joint law changes the problem}\label{sec:6}
Suppose $m$ draws share the same input and all prices are one. Changing just one weight changes the distribution of the number of times that label occurs. Even if every individual change has a small cost, the sampler must also deal with simultaneous changes in many coordinates. For coordinate $i$, let
\[
 p_i^-=\frac{L_i}{S_i+L_i},\quad p_i^+=\frac{U_i}{S_i+U_i},\quad
 D_i(m)=\TV\left(\Bin(m,p_i^-),\Bin(m,p_i^+)\right),
\]
with $S_i=W-w_i$. Write $R_m=\sup_{v,v'\in\mathcal W}\TV(P_v^{\otimes m},P_{v'}^{\otimes m})$ for the diameter of the possible output laws. Total variation is half the $\ell_1$ distance.
\begin{thm}[Joint read cost]\label{thm:5}
One rule depending only on public data satisfies, with $H=\max\{R_m,\sum_i D_i(m)\}$,
\[
          H\ \le\ \OPT_m(w)\ \le\ \E_w|\Read|\ \le\ 48 H
\]
at every input. The factor 48 is a proved upper bound for the two-mode doubling sampler of Section~\ref{sec:6.3}. We make no tightness claim for this rule or for the best simultaneous factor.
\end{thm}
\paragraph{Necessity.} Couple the runs at $w$ and at the two endpoints for $i$ with the same tape. The event of reading $i$ is identical on all three inputs. Without a read the counts of $i$ must agree, so its read probability is at least $D_i(m)$. This is also the distance for the full endpoint laws. Conditional on the count, the locations of $i$ are uniform and the distribution of other labels is unchanged. The event of any read is independent of the input and therefore has probability at least $R_m$. These bills may overlap, which explains the maximum. Both terms are used to analyze the cost. The sampler needs neither $D_i(m)$ nor $R_m$ as input.

\paragraph{A separation even with a shared cache.}
Consider independent one-label programs with separate random tapes, using a shared cache solely to answer repeated requests. Each virtual read plan must hit $i$ with probability at least $D_i(1)$. The union thus costs at least $1-(1-D_i(1))^m$ for this coordinate. With $w_2=1$ fixed and $w_1\in[1,1+1/m]$, we have $D_1(1)=1/(4m+2)$, so the bound tends to $1-e^{-1/4}$. But a single binomial count for label 2 followed by uniform placement costs exactly $D_1(m)=\Theta(m^{-1/2})$ by \eqref{eq:5}--\eqref{eq:6} below. The distinction concerns independence of the read plans. All methods must deliver independent labels.

\subsection{How to sample a count}\label{sec:6.1}
For a Poisson mean or binomial success probability known to lie in $[a,b]$, write $\pi_x(k)$ for a count probability at parameter $x$. The common submass
\[
                       g(k)=\min\{\pi_a(k),\pi_b(k)\}
\]
is valid at every intermediate parameter by log concavity of each atom in $x$. With probability $\sum g$ draw proportionally to $g$ without evaluating $x$. Otherwise reveal $x$ and sample proportionally to $\pi_x-g$. The query probability is exactly $\TV(\pi_a,\pi_b)$.

One implementation proposes from $\pi_a$ and accepts $k$ with probability $g(k)/\pi_a(k)$. On rejection reveal $x$ and use independent proposals from $\pi_x$, accepting with probability $1-g(k)/\pi_x(k)$. Conditional retries can be arbitrarily long. Each proposal only requires evaluating the mass ratios at the proposed count.

\paragraph{Upper and lower estimates.}
Write $D_{\rm P}$ for the distance between two Poisson laws and $D_{\rm B}$ for that between two binomials of the same size. For ordered parameters
\[
 \begin{aligned}
 D_{\rm P}(a,b)&\le\min\{1,b-a,\sqrt b-\sqrt a\},\\
 D_{\rm B}(N,p,q)&\le\min\{1,N(q-p),\sqrt{2N}(\sqrt q-\sqrt p)\}
                   &&(q\le 1/2).
 \end{aligned} \tag{5}\label{eq:5}
\]
The linear estimates follow by independent Poisson increments and shared uniform trials. For affinity $\rho=\sum_k\sqrt{\pi_a(k)\pi_b(k)}$, Cauchy--Schwarz yields $\TV\le\sqrt{1-\rho^2}$. The Poisson affinity is $\exp[-(\sqrt b-\sqrt a)^2/2]$. For the binomial use the product of Bernoulli affinities with $1-\rho^{2N}\le2N(1-\rho)$ for single-trial $\rho$. When $q\le1/2$, the square-root gap for the complementary probabilities is no larger than that for $p,q$.

The order of the binomial distance is known from Liu et al.~\cite[Theorem 5]{r21}. Related bounds for ordered Poisson--binomial parameters follow from Kontorovich~\cite[Theorem 1.2]{r22}. We include a proof to make our constants explicit. For any $0\le p<q\le1$ let $\delta=q-p$ and $v=\max_{p\le x\le q}x(1-x)$. We will use
\[
 D_{\rm B}(m,p,q)\ \ge\
 \frac{m\delta}{\sqrt{1+12(m-1)v+(m-1)^2\delta^2}} .\tag{6}\label{eq:6}
\]
The linear regime matters for rare labels. The square-root regime explains how much can be saved by coupling requests across the $m$ positions.

\subsection{Bounding the cost of retries}\label{sec:6.2}
\paragraph{Proof of \eqref{eq:6}.} Differentiating the upper binomial tail at $k+1$ with respect to $x$ gives $m\Prob(\Bin(m-1,x)=k)$ by telescoping. Take $\Theta$ uniform on $[p,q]$ and $Y\mid\Theta\sim\Bin(m-1,\Theta)$. Integrating this derivative gives $D_{\rm B}\ge m\delta M$ for the maximum atom $M$ of $Y$. Adding independent uniform noise on $[-1/2,1/2]$ yields a density bounded by $M$ and variance $\operatorname{Var}Y+1/12$. At distance greater than $s$ from the mean there is mass at least $(1-2Ms)_+$. Integrating this against $2s\,\mathrm ds$ bounds the variance below by $1/(12M^2)$. Finally $\operatorname{Var}Y\le(m-1)v+(m-1)^2\delta^2/12$ by total variance.

For any read probability $P$, squaring \eqref{eq:6} and using $P\le1$ gives the useful implication
\[
 \frac{P}{m\delta}\le A,\quad \frac{P\sqrt v}{\sqrt m\,\delta}\le B
 \quad\Longrightarrow\quad P\le\sqrt{1+A^2+12B^2}\,D_{\rm B}. \tag{7}\label{eq:7}
\]
Zero widths require no read and are omitted from divisions.

The next estimate will control two kinds of read probabilities. One scales with exposure and the other with its square root. We count even a repeated request at its full price for this estimate, so any cache savings only help.
\begin{claim}[Doubling]
At $t_r=2^r t_0$, take fresh counts with total $\Pois(\lambda t_r)$, $\lambda\ge A_0>0$, until the total reaches $m$. Put $a=A_0t_0/m\in(0,1]$. Define
\[
 B_\alpha=\frac{\sum_{r\ge0}t_r^\alpha\Prob(\text{reach }r)}{(m/A_0)^\alpha}.
\]
Then $B_1\le4,\ B_{1/2}\le5$, improving to $7/2$ and $3$ respectively when $a=1$.
\end{claim}
\begin{proof}
For $r\ge1$ a previous failure is necessary, with probability bounded by $\Prob(G>A_0 t_{r-1})$ for $G$ the unit-rate $m$th arrival time. This proves termination. We only need the marginal tail at each attempt, so one auxiliary $G$ may bound every term of the sum. Let $g=G/(ma)$, $q=2^\alpha$, $c=q/(q-1)$. The sum of $q^r$ over $r\ge1$ with $2^{r-1}<g$ is at most $c(qg^\alpha-1)_+$. Markov's inequality for the count by time $m a x$ gives $\Prob(g<x)\le ax$. Thus
\[
 \E(1-qg^\alpha)_+\le\int_0^1 a(s/q)^{1/\alpha}\,\mathrm ds
 =\frac{a\alpha}{2(1+\alpha)} .
\]
Use $\E g^\alpha\le a^{-\alpha}$ to get $B_\alpha\le cq+a^\alpha[1-c+ca\alpha/(2(1+\alpha))]$. The bracket is nonpositive in both cases. Substitution gives the bounds.
\end{proof}

\subsection{A sampler for all boxes}\label{sec:6.3}
The simplest count sampler can overpay for a single very large weight. When the corresponding label is almost certain, a large uncertainty about the weight can have a tiny effect on the law. Use a different simulation when this possibility can be detected from the endpoints.

\paragraph{Decide once from public bounds.}
Look for an $h$ with $L=L_h>V=\sum_{j\ne h}U_j$. At most one exists. With no such label use the standard mode. If $h$ exists, write $U=U_h$. Use the normalized mode if $U\le2L$ or $mV<L$. Use standard mode otherwise.

\paragraph{Standard mode.} Start at $t_0=m/\sum_j U_j$. At each attempt draw independent counts with means $t w_i$ by the submass method of Section~\ref{sec:6.1} applied to Poisson laws on $[t L_i,t U_i]$.

\paragraph{Normalized mode.} Start at $t_0=m$. Draw a Poisson count with mean $t$ for label $h$. For all rivals draw independent Poisson counts with means $2t w_j/L$ by the same submass method. Regard their total $N$ as a collection of labeled balls. To thin it, generate
\[
                   K\sim\Bin\left(N,\frac L{2w_h}\right)
\]
by the submass method on $[L/(2U),1/2]$. Keep a uniform $K$-subset of those $N$ balls. Conditional on the original balls this is exactly independent Bernoulli retention. Consequently the retained rival counts are independent Poisson variables with means $t w_j/w_h$, independent also of the count for $h$.

\paragraph{The same exit in either mode.}
If the final total is below $m$, discard the counts, double $t$ and use fresh random choices. Cache exact reads throughout. Otherwise shuffle all final balls uniformly and return the first $m$ labels.

The total has law $\Pois(tW)$ or $\Pois(tW/w_h)$, respectively. Given the total alone, independent Poisson counts have a multinomial law, so the ordered balls are iid from $P_w$. This conclusion averages over count vectors of the given size. Conditioning on a specific count vector would generally destroy independence. Success depends only on the total. At a fixed input, use fresh randomness at each attempt and let the cache answer nominal requests. The new counts then have their prescribed law conditional on the complete past. Termination follows from Section~\ref{sec:6.2}.

\subsection{Cost of the standard mode}\label{sec:6.4}
Let $P_i$ denote the probability of reading coordinate $i$, and abbreviate $D_i(m)$ by $D_i$. Express its endpoints $\ell,u$ and the sum $s$ of the remaining true weights in the same units. The endpoint probability difference $\delta$ and maximum variance $v$ of a Bernoulli trial as in \eqref{eq:6} satisfy
\[
 F=\frac{(s+\ell)(s+u)}{s},\qquad
 \delta=\frac{u-\ell}{F},\qquad
 F\sqrt v\le\frac{s+u}{\sqrt s}\sqrt u . \tag{8}\label{eq:8}
\]
Indeed $\sqrt v$ maximizes $\sqrt{sx}/(s+x)$ over $x\in[\ell,u]$.

\paragraph{Ordinary coordinates.} Use $W$ as unit. Sum \eqref{eq:5} over reached attempts with $A_0=W$ in the doubling bound, allowing charges even for cached reads. This gives
\[
 P_i\le\min\{1,4m(u-\ell),5\sqrt m(\sqrt u-\sqrt\ell)\}.
\]
Whenever $w_i\le2S_i$, we have $1/3\le s\le1$ and $\ell\le1-s$. For $u\le5/6$ this implies $F\le7/2$ and $F\sqrt v\le(7\sqrt3/6)\sqrt u$ since $\sqrt s+(5/6)/\sqrt s$ is maximal at the left endpoint. Taking $A=14$ and $B=35\sqrt3/6$ in \eqref{eq:7} gives $P_i\le\sqrt{1422}\,D_i<38D_i$ for positive width. For $u>5/6$, testing just the first label gives
\[
 D_i\ge\delta\ge \frac{5/6}{s+5/6}-(1-s)
             =\frac{s(s-1/6)}{s+5/6}\ge 1/21.
\]
Thus $P_i\le38D_i$ throughout this range as well.

\paragraph{The only possible exception.} If $w_i>2S_i$, label $i$ has probability above $2/3$. In the absence of a publicly guaranteed majority, lowering it and raising all rivals gives probability at most $1/2$, so $R_m\ge1/6$. With a guaranteed majority in standard mode, the diameter test in Section~\ref{sec:6.5} gives $R_m\ge2/15$. Hence in both cases the expected total is at most
\[
                38\sum_i D_i + (15/2)R_m \le (38+15/2)H<48H
\]
when $H>0$. At $H=0$ no reads are needed.

\subsection{A known majority}\label{sec:6.5}
\paragraph{Diameter test.} Let $L>V$ and $U>2L$. Set $x=V/L$. Compare $h$ at $L$ and $2L$ with rivals at their upper endpoints. For $k\le m$ with $y=kx\le1$, testing whether the first $k$ outputs all equal $h$ yields
\[
 R_m\ge(1+x/2)^{-k}-(1+x)^{-k}
 =y\int_{1/2}^1(1+ty/k)^{-k-1}\,\mathrm dt
 \ge\frac{y}{(2+y)(1+y)} .
\]
For $0\le u\le1$ the derivative in $k\ge1$ of $(k+1)\log(1+u/k)$ is at most $u/k-(1+1/k)u/(k+u)\le0$. Hence the integrand is smallest at $k=1$. If $mx\ge1$, $k=\lfloor1/x\rfloor$ gives $y\in[1/2,1]$, so the bound is at least $2/15$.

\paragraph{Normalized mode with $U\le2L$.} Use units of $L$ and doubling with $A_0=1$, $a=1$. For each rival, $s\ge1$, $u<1$ and $s+u\le3$ even at its upper endpoint. Thus
\[
 P_j\le\min\{1,7m(u-\ell),3\sqrt{2m}(\sqrt u-\sqrt\ell)\}.
\]
Since $(s+u)/\sqrt s\le\min(s+1,3)/\sqrt s\le3/\sqrt2$, \eqref{eq:8} gives $F\le9/2$ and $F\sqrt v\le(3/\sqrt2)\sqrt u$. Use $A=63/2$, $B=9$ in \eqref{eq:7} to get $P_j\le45D_j$.

For $h$ write $e=(U-L)/L$, $s=S_h/L<1$. The retention interval lies in $[1/4,1/2]$ with width at most $e/2$ and square-root gap at most its width. Given reach, $\E N=2ts$. By \eqref{eq:5} and Jensen the attempted read costs at most $e\min(ts,\sqrt{ts})$. Thus
\[
 P_h\le\min\{1,(7/2)ems,3e\sqrt{ms}\}.
\]
For the minority count $\delta=es/[(1+s)(1+s+e)]$, $v=s/(1+s)^2$. Use $A=21$, $B=9$ in \eqref{eq:7} to give $P_h\le38D_h$.

\paragraph{Normalized mode with $U>2L$.} Here $y=mV/L<1$. The linear Poisson bound gives total rival cost at most $7y$. The retention step costs at most $N/2$ on each attempt, so $P_h\le\min(1,7y/2)$. Apply the diameter test at $k=m$. The ratio of cost to $R_m$ is at most $(2+3y+y^2)[7+\min(7/2,1/y)]$. For $y\le1/2$ this is at most $315/8$. Above $1/2$ it equals $17+22y+7y^2+2/y$, increasing to 48. This proves Theorem~\ref{thm:5}. \hfill$\square$

\subsection{Keeping the labels from every attempt}\label{sec:accumulate}

Discarding a short batch makes the analysis simple. It also wastes labels whose conditional distribution is already correct. We can keep them by changing only the stopping rule. This observation applies to both modes, including the thinning step.

\begin{cor}[Accumulating batches]\label{cor:acc}
Use the mode, initial exposure and doubling schedule of Section~\ref{sec:6.3}. Shuffle each final batch independently, append it to the previous batches and stop as soon as the total length reaches $m$. Return the first $m$ labels. This gives the exact product law. Under a coupling with the restart rule, the set of paid reads is a subset of its read set on every terminating run. Thus the expected unit cost is at most $48H$.
\end{cor}
\begin{proof}
At a fixed input, generate a common sequence of independent attempts. Use the same nominal requests in each, with the cache serving only to answer them. Write $N_r$ for the final count of attempt $r$, after any thinning. The stopping indices satisfy
\[
 \min\{r:\textstyle\sum_{j=0}^{r}N_j\ge m\}
 \ \le\ \min\{r:N_r\ge m\}.
\]
The right side is finite almost surely. Every request on the left occurs in the same attempt on the right. This proves the inclusion before any averaging.

Condition on the finite list of batch sizes up to the earlier stop. The stop uses only those sizes. In each batch the shuffled labels have product law given its size, and the batches are conditionally independent. Their first $m$ labels therefore have law $P_w^{\otimes m}$ for every admissible size list. Averaging over lists proves the assertion.
\end{proof}

\begin{figure}[htbp]
\centering\small
\setlength{\fboxsep}{0pt}
\newcommand{\batchbar}[3]{\colorbox{#1}{\makebox[#2]{\rule[-3pt]{0pt}{15pt}#3}}}
\begin{tabular}{@{}ll@{}}
\toprule
Rule & Labels in successive batches, target $m=6$\\
\midrule
Restart & \batchbar{black!10}{36pt}{2}\hspace{3pt}\batchbar{black!10}{72pt}{4}\hspace{3pt}\batchbar{ink}{108pt}{\color{white}6}\batchbar{black!10}{18pt}{1}\\[3pt]
Accumulate & \batchbar{ink}{36pt}{\color{white}2}\hspace{3pt}\batchbar{ink}{72pt}{\color{white}4}\quad stop\\
\bottomrule
\end{tabular}
\caption{Two stopping rules on the same sequence of final batch sizes $2,4,7$. Dark segments are returned and light segments are discarded. Accumulation avoids the third attempt. Its saving in distinct reads depends on what the cache already contains.}
\label{fig:batches}
\end{figure}

For one draw, use Theorem~\ref{thm:3} at unit prices to get its smaller factor. For $m>1$, Figure~\ref{fig:batches} illustrates why continuing with fresh joint batches can help. The empirical study below tests a different, one-shot policy. It completes a short batch with independent programs and can lose the constant guarantee.

\section{From model scores to intervals}\label{sec:7}
How much of the theoretical separation remains when score intervals come from real weights? We study repeated next-token draws at a single prefix, a setting relevant to sampling many continuations at the same branch point.

\paragraph{Matched inputs.}
Use Pythia-160M and SmolLM2-135M~\cite{r15,r16}. For each model take 32 examples apiece from TinyStories validation, GSM8K training questions with worked answers, and Turtle or PIL drawing completions used as inert text~\cite{r17,r18,r19}. Take the first 64 tokens without added special tokens. Walk the same source rows for both models, excluding short sequences and duplicates under either tokenizer. Initial source slots are $1500,1000,10000$ respectively, indexed from zero. The companion files record the precise choices. We chose both models and all three sources deliberately.

\paragraph{Target.} Run the unmodified causal backbone on CPU in FP32 evaluation mode. Save the hidden state $h$ entering the output head at the last position. Recompute each $z_i=h^\top A_i$ with the actual row $A_i$ in binary64. Use unprocessed weights $\exp z_i$ at temperature one. We include all 50,304 Pythia output rows, including 27 beyond the tokenizer vocabulary, and all 49,152 SmolLM2 rows. SmolLM2 ties input and output weights. These choices define a numerical target distinct from native generation with masks and rounded logits.

\paragraph{Local representation.} Store $\sigma_i=\|A_i\|_\infty/127$, a signed byte per component $Q_i=\operatorname{round}(A_i/\sigma_i)$, and the norm $r_i=\|A_i-\sigma_iQ_i\|_2$. Use zero code for a zero row. If $d$ is the hidden width, the center and radius are
\[
 b_i=\sigma_i h^\top Q_i,\quad
 a_i=\|h\|_2 r_i+10^{-10}[1+\|h\|_2(127\sqrt d\,\sigma_i+r_i)] .
\]
The first term follows from Cauchy--Schwarz. The extra term is a numerical margin checked empirically. Set $L_i=\exp(b_i-a_i)$ and $U_i=\exp(b_i+a_i)$. For this section $C=\sum_i\exp b_i$. The full local scan, its storage, and all local random sampling are free in the measurement. The private information is one precise score at a time.

\subsection{Comparators and what they measure}\label{sec:7.1}
Let $G_m(x)=1-(1-x)^m$, $V_i=\sum_{j\ne i}U_j$ and $S_i=W-w_i$. For independent programs sharing only a cache, sum $G_m(x_i)$ over coordinates using the single-draw request probabilities below. All intervals in the panels have positive width.
\begin{center}
\begin{tabular}{ll}\toprule
Method & Single-draw request probability or lower bound\\\midrule
Required acquisition~\cite{r1} & $U_i/(S_i+U_i)$\\
Lower squeeze & $(U_i-L_i)/(S_i+U_i)$\\
Squeeze with early exit & $s_i=\dfrac{U_i-L_i}{S_i+U_i}\dfrac{V_i}{V_i+L_i}$\\[4pt]
Ascending race with singleton exit & $U_i/(S_i+U_i)-L_i/(V_i+L_i)$\\
Independent-program floor & $D_i(1)$\\\bottomrule
\end{tabular}
\end{center}
\paragraph{Rejection.} Propose $j$ proportionally to $U_j$ and mark it uniformly on $[0,U_j]$. Accept the first mark at most $w_j$. In the lower squeeze a mark at most $L_j$ passes for free. A first proposal of $i$ competes with a prior accepted rival, and a certain first $i$ also ends the search without reading. This proves the first two rows.

At an uncertain $i$, look forward through further uncertain marks of $i$ until a certain $i$ or another label appears. In the former case return $i$ for free. Otherwise resolve the current mark and keep all buffered proposals in order if needed. Conditional on reaching the first uncertain $i$ in the ordinary stream, the certain mark wins this lookahead with probability $L_i/(V_i+L_i)$. An earlier shortcut on a rival would preclude this first encounter even in the ordinary stream. This proves the third row.

\paragraph{Race.} Ascending order alone reads $i$ if its earliest time beats every rival's true time. The singleton exit removes exactly those cases where its latest time beats every rival's earliest time. The two exponential probabilities give row four.

\paragraph{Floors.} Write $I=\sum_i G_m(D_i(1))$ and $J_*=\sum_i D_i(m)$. Section~\ref{sec:6} gives $I$ for independent plans and $J_*$ for arbitrary joint plans. We omit the global diameter in $J_*$, so this last comparison may be conservative.

\subsection{The initial experiment}\label{sec:7.2}
Use the standard Poisson construction on all prefixes, including 16 SmolLM2 cases with a guaranteed majority. This isolates the effect of the starting time. Neither column below evaluates the full switching rule. The theoretical switching rule is assessed separately on small cases. Compare $t_0=m/\sum_i U_i$ with a buffered start $(m+3\sqrt m+3)/C$. Both double and discard on failure. The buffered start has no uniform query guarantee here.

\paragraph{Cost brackets.} At time $t$ set $d=D_{\rm P}(tL_i,tU_i)$ and $F=\Prob(\Pois(tW)<m)$. If $i$ is still unread, it is requested with probability $d$. The chance of carrying it forward unread is bounded by
\[
 \max(0,F-d)\le\Prob(\text{failure and no request of }i)\le\min(F,1-d).
\]
Use each bound recursively, multiplying the surviving mass by the next $d$ to count new reads. The sum of remaining upper masses bounds any tail. We stop below $10^{-9}$ reads. This argument requires fresh draws at each attempt. It allows dependence between a request and failure within the same attempt.

\begin{center}
\small
\begin{tabular}{@{}rr rrr rr r@{}}
\multicolumn{8}{c}{\textbf{Mean distinct reads over 96 prefixes per model}}\\[4pt]
\toprule
 & $m$ & $J_*$ & $I$ & Early exit & Standard & Buffered & Wins\\\midrule
Pythia & 1 &11.92&11.92&12.02&14.56--18.13&53.04--53.12&0\\
 & 16 &95.16&95.24&95.25&190.55--202.63&150.93--151.35&0\\
 & 256 &630.88&631.36&631.36&1217.58--1251.70&710.28--720.22&0\\
 &4096&3336.26&3339.48&3339.48&5641.92--5718.41&3888.39--4088.34&0\\\midrule
Smol &1&1.75&1.75&1.89&2.32--3.08&7.26--7.27&0\\
 &16&11.86&12.46&12.52&21.13--22.80&18.03--18.06&0\\
 &256&63.40&66.39&66.40&112.41--115.24&70.70--70.90&4\\
 &4096&317.48&332.25&332.25&551.90--553.45&335.14--343.80&42\\\bottomrule
\end{tabular}
\end{center}
Wins count prefixes whose buffered upper estimate is below $I$ by more than $10^{-6}$. Both designs lose on average at every size, even comparing their lower estimates with early exit. For $m=4096$ mandatory acquisition costs 3,340.98 and 344.69 reads respectively. In this panel early exit is already close to its independent floor. The full tables include source splits and all controls.

\subsection{Keeping an incomplete sample}\label{sec:7.3}
The first experiment suggested two sources of waste. An excessive number of Poisson balls triggers unnecessary reads. An insufficient number forces a restart that discards useful labels. We chose the following variant after inspecting the initial results. It has its own input-dependent bound. Unlike Corollary~\ref{cor:acc}, it changes the way later labels are sampled, so the read-set inclusion no longer applies.

\paragraph{One attempt, then complete.} Take a standard Poisson sample at time $t$. If at least $m$ balls appear, use the ordinary exit. Otherwise randomly order all the balls and append enough independent single-label draws with the early exit from Section~\ref{sec:7.1}. Each uses the original intervals and fresh randomness. The cache only answers repeated requests. Conditional on the total, the prefix and suffix are independent iid samples from the same law. Thus the full tuple has the right law regardless of how often completion is needed.

\paragraph{Why an unguarded independent fill can be expensive.}
Return to $w_2=1$ and $w_1\in[1,1+1/m]$ from Section~\ref{sec:6}. At $w_1=1$ let $N$ be the pilot total and $K=(m-N)_+$. Whenever $\E N\le3m/4$, we have $\E K\ge m/4$. For instance, centering the interval on the log scale gives $C=1+\sqrt{1+1/m}$. At $t=0.75m/C$ this yields $\E N=2t\le3m/4$. If the pilot read the first weight, its cost is already one. Otherwise each fresh one-label program must request it with probability at least $\delta=1/(4m+2)$. Conditional on the pilot history the chance of paying at least once is therefore at least $1-(1-\delta)^K$. Concavity on $[0,m]$ gives
\[
 \Pr(\text{pay for the first weight})\ge
 \frac{\E K}{m}\big[1-(1-\delta)^m\big]
 \ge \frac{1-(1-\delta)^m}{4}.
\]
The lower bound stays positive as $m$ grows, while the joint optimum is $\Theta(m^{-1/2})$. Retaining a partial sample can therefore leave a factor of order $\sqrt m$ on this example. The argument depends on independent completion programs sharing only a cache.

\paragraph{An analytic upper bound.} Write $d_i=D_{\rm P}(tL_i,tU_i)$ and $Z_i$ for the total first-stage count outside $i$. The event of no first-stage read of $i$ is independent of $Z_i\sim\Pois(t S_i)$. Regardless of its own count, the number to append is at most $(m-Z_i)_+$. The chance of hitting $i$ in $k$ independent completion programs is $1-(1-s_i)^k$, concave in $k$. Thus the cost is at most
\[
 B(t)=\sum_i\left[d_i+(1-d_i)\{1-(1-s_i)^{q_i}\}\right],
 \qquad q_i=\E (m-Z_i)_+ . \tag{9}\label{eq:9}
\]
This bound charges every first-stage read even if none of its balls is used. For $\lambda=tS_i$ let $F_j=\Prob(\Pois(\lambda)<j)$. Shifting the Poisson sum gives $q_i=mF_m-\lambda F_{m-1}$.

\paragraph{Initial panel, exploratory.} At $m=4096$ the upper bounds averaged as follows. Numbers in parentheses count prefixes beating $I$ by more than $10^{-6}$ out of 96.
\begin{center}
\begin{tabular}{lrr}\toprule
Exposure & Pythia & SmolLM2\\\midrule
$m/\sum U_i$ & 3339.49 (0) & 331.65 (96)\\
$(m+3\sqrt m+3)/C$ & 3419.50 (20) & 325.99 (65)\\
$m/C$ & 3370.75 (42) & 319.72 (94)\\
$0.75m/C$ & 3338.48 (96) & 325.35 (96)\\\bottomrule
\end{tabular}
\end{center}
We fixed the last rule for a disjoint replay because of the paired results on both models. Its performance on this panel influenced the choice.

\subsection{A disjoint replay}\label{sec:7.4}
Before collecting new scores we fixed $m=4096$ and $t=0.75m/C$ as the primary replay and $t=m/C$ as a sensitivity check. New scans began at slots $3000,2300,14000$ respectively. We rejected repeats from the first panel and within the second panel under both tokenizers. Each source still supplied 32 paired examples.

\begin{center}
\begin{tabular}{llrrrr}\toprule
Model & Source & Joint floor & Indep.\ floor & Retained upper & Min.\ gap\\\midrule
Pythia & Stories & 3000.49 & 3003.33 & 3002.47 & 0.012\\
 & Arithmetic &5261.49&5266.66&5265.08&0.303\\
 & Drawing &1603.57&1605.08&1604.60&0.033\\
 & \textbf{All} &3288.52&3291.69&3290.72&0.012\\\midrule
SmolLM2 & Stories &287.47&302.54&295.56&0.129\\
 & Arithmetic &468.43&486.94&478.27&0.096\\
 & Drawing &188.10&193.40&190.91&0.591\\
 & \textbf{All} &314.67&327.63&321.58&0.096\\\bottomrule
\end{tabular}
\end{center}
The three central columns are means of $J_*, I$ and $B(t)$ in reads. The last column is the smallest within-prefix difference $I-B(t)$ before rounding. All 192 model--prefix evaluations on 96 matched source rows clear the tolerance. The gaps $1-\overline{B(t)}/\overline I$ between mean bounds are $0.02945\%$ and $1.84629\%$, respectively. Every replay $J_*$ here exceeds one and so equals $H$, since $R_m\le1$.

\paragraph{Practical headroom.} Write $S$ for the expected cost of the feasible early-exit scheme. The possible improvement over this independent method satisfies
\[
                 S-B(t)\le S-\OPT_m(w)\le S-J_*.
\]
Averaging gives a range of $0.970$ to $3.170$ reads for Pythia and $6.050$ to $12.960$ reads for SmolLM2, to three decimals. Even a perfect joint strategy saves at most about $0.0963\%$ and $3.956\%$ of the respective mean costs under this model.

\paragraph{Sensitivity.} The $m/C$ start improved the SmolLM2 mean upper bound to 317.48 but won on 91 of 96 examples. On Pythia the mean upper estimate of 3314.94 exceeded the independent floor and only 34 cases cleared the threshold. With the primary fraction and 256 draws, the mean upper estimate again exceeded the Pythia floor and only 16 cases cleared it. At one draw this fraction certified no improvement on either model. An upper bound above a lower bound leaves the ordering of the actual costs unresolved.

\paragraph{Interpretation.} The paired margin shows a small separation in the interval oracle on these records, subject to numerical error. Fixed input scans and repeated model use do not support population confidence intervals. The apparent benefit is too small on Pythia to motivate a deployment decision without measuring local cost.

\section{Verification and scope}\label{sec:8}
\paragraph{Score checks.} Each panel contains 9,547,776 scores. Every binary64 recomputation lay within its interval. On the first panel, mean logit radii were 3.55 for Pythia and 1.88 for SmolLM2. The largest errors relative to their radii were 0.187 and 0.202. The mean upper-total ratios $(\sum U_i)/W$ were 33.18 and 4.30. The corresponding mean $C/W$ values were 1.011 and 0.995. On the replay every error was below 0.20 times its radius. These observations explain the difference between the two starts. They give no worst-case certificate for predicting $W$ with $C$.

\paragraph{Numerical integration.} Endpoint likelihood ratios cross at most once. We compute binomial and Poisson distances by tail differences there, using stable elementary forms at zero. Some Pythia logit ranges exceed 800. Direct maximum subtraction underflowed in an initial implementation. We instead shift the largest log upper endpoint to 170, which preserves the target law and keeps the absolute input weights positive in these panels. Some negligible probabilities can still underflow. The displayed bounds are numerical evaluations without directed rounding.

A separate calculation used direct count sums, rational toy instances and independent formulas. On ten first-panel prefixes it checked 80 retry brackets and 160 retained-sample bounds. All 3,072 retained-sample estimates in the replay were recalculated. The maximum discrepancy in the replay upper estimates was below $2\cdot10^{-10}$ reads. The programs \texttt{anchor.py} and \texttt{races.py} check the anchor witness and small race instances. The programs \texttt{joint.py} and \texttt{retain.py} test ordered tuple frequencies under the two ways of handling a shortage. The latter also checks 11,664 buffered lookahead paths.

\subsection{Reading the evidence}

\paragraph{Accumulation.}
The guarantee in Corollary~\ref{cor:acc} compares two stopping rules for the same fresh batches. The extra verification script conditions on three binary-label batch sizes in $\{0,1,2,3,4\}$, with $m\in\{1,2,3\}$, keeping the 339 size and target combinations where a restart would finish. For each success probability $1/2$ and $2/5$, it enumerates a binomial count followed by a uniform choice of positions. All 3,000 returned word probabilities agree with the product law in rational arithmetic. Enumerating every two-label request mask per batch gives 21,696 set comparisons, with 135 strict inclusions. These are exhaustive counts on a finite test set. The masks have no probabilistic weights in this check.

\paragraph{From per-prefix estimates to the reported gaps.}
The supplementary tables contain one record per model, prefix, draw count and starting rule. The independent aggregation script reconstructs 64 summary rows from 6,144 records. It evaluates two distinct questions from the same replay data.
\begin{itemize}
\item Does the retained upper estimate improve on the independent lower bound at \emph{each} tested prefix? This uses the paired difference $I-B(t)$ and the fixed numerical tolerance. The smallest differences are $0.01248$ and $0.09645$ reads respectively.
\item How much could any joint method save relative to the early-exit rule \emph{on average}? This uses $1-\overline{J_*}/\overline{S}$, giving $0.09631\%$ and $3.95581\%$. This quantity bounds the potential improvement even when a procedure achieving the lower bound is unknown.
\end{itemize}
The checks use the formulas above and archived records. They measure neither the workload frequency of repeated draws nor the cost of generating a batch.

\paragraph{What remains open.} The guarantees concern reads in an ideal oracle. Exact real arithmetic, locality of a full vocabulary summary, and a large number of repeated draws at one hidden state are substantial assumptions. The numerical samplers are test implementations for moderate inputs and can raise on representability or retry limits. Restarting failed calls could bias the answer. We have no bitwise, latency, bandwidth, energy or end-to-end generation guarantee.

For one label at unit prices our bounds leave a gap between $1.5$ and $1.727$ when algorithms may choose the coupling. The weighted sharpness result concerns the saved-marks rule alone. For many draws the diameter term deals with one exceptional coordinate. The factor $48$ is specific to this analysis of the two-mode construction. We claim neither the best available factor nor a general price guarantee for that construction.

\end{document}